\documentclass[11pt,a4paper]{article}
\usepackage[margin=25mm,top=25mm,bottom=25mm,headheight=15pt,headsep=7mm]{geometry}
\usepackage{times,amsmath,amssymb,booktabs,array,fancyhdr,xcolor}
\definecolor{ink}{RGB}{22,47,74}
\definecolor{teal}{RGB}{0,100,102}
\definecolor{pale}{RGB}{231,244,243}
\definecolor{subtle}{RGB}{78,99,118}
\usepackage[colorlinks=true,linkcolor=teal,citecolor=teal,urlcolor=teal,unicode]{hyperref}
\hypersetup{pdftitle={Typical and Extremal Capacity Gaps for Total-Value Greedy in Unbounded Knapsack},
pdfsubject={Exact equality and rare exceptions in doubling windows},
pdfauthor={Yin Haining}}
\ifdefined\pdfglyphtounicode
\pdfglyphtounicode{parenleftbig}{0028}
\pdfglyphtounicode{parenleftBig}{0028}
\pdfglyphtounicode{parenleftbigg}{0028}
\pdfglyphtounicode{parenrightbig}{0029}
\pdfglyphtounicode{parenrightBig}{0029}
\pdfglyphtounicode{parenrightbigg}{0029}
\pdfglyphtounicode{bracketleftbig}{005B}
\pdfglyphtounicode{bracketrightbig}{005D}
\pdfglyphtounicode{ceilingleftbig}{2308}
\pdfglyphtounicode{ceilingleftBig}{2308}
\pdfglyphtounicode{ceilingrightbig}{2309}
\pdfglyphtounicode{ceilingrightBig}{2309}
\pdfglyphtounicode{floorleftbigg}{230A}
\pdfglyphtounicode{floorrightbigg}{230B}
\pdfglyphtounicode{braceleftbigg}{007B}
\pdfglyphtounicode{braceleftBigg}{007B}
\pdfglyphtounicode{bracerightbigg}{007D}
\pdfglyphtounicode{summationtext}{2211}
\pdfglyphtounicode{summationdisplay}{2211}
\pdfglyphtounicode{producttext}{220F}
\pdfglyphtounicode{radicalbig}{221A}
\pdfglyphtounicode{vextendsingle}{007C}
\fi
\newcommand{\claim}[1]{\par\smallskip\noindent{\bfseries\color{ink}#1.}\ }
\newcommand{\done}{\unskip\nobreak\hfill$\square$}
\newcommand{\fl}[1]{\left\lfloor#1\right\rfloor}
\newcommand{\ceil}[1]{\left\lceil#1\right\rceil}
\newcommand{\fr}[1]{\left\{#1\right\}}
\newcommand{\ee}{\mathrm e}
\newcommand{\PP}{\mathbb P}
\newcommand{\EE}{\mathbb E}

\newcommand{\Wcal}{\mathcal W}

\newcommand{\lcm}{\operatorname{lcm}}
\newcommand{\keybox}[1]{\par\medskip\noindent\begingroup\setlength{\fboxsep}{9pt}%
\colorbox{pale}{\parbox{\dimexpr\linewidth-2\fboxsep\relax}{\color{ink}#1}}\endgroup\par\medskip}
\newcommand{\topic}[1]{\clearpage\section[#1]{\color{ink}#1}}
\newcommand{\subpage}[1]{\clearpage\subsection*{\color{ink}#1}}
\begin{document}
\noindent{\color{ink}\fontsize{21}{24}\selectfont\bfseries
Typical and Extremal Capacity Gaps for\\[2pt]
Total-Value Greedy in Unbounded Knapsack\par}
\vspace{5pt}
\noindent{\large\bfseries Yin Haining}\quad
{\small Independent Researcher\quad
\href{https://orcid.org/0009-0002-0767-5417}{ORCID 0009-0002-0767-5417}}\par
\smallskip
\noindent\textbf{Abstract.} Fix a positive integer minimum weight in unbounded knapsack. At each integer capacity we compare the worst ratios of optimal to greedy profit for total-value greedy over all menus and over menus with at most $j$ distinct weights. For large $j$ the largest gap over capacities is positive and attained. In any doubling interval containing a capacity that reaches a fixed positive fraction of this maximum, the proportion of capacities with a positive gap is at most $\exp(-c j^{3/2})$ for some $c>0$ independent of the interval and $j$.

\claim{Two extrema at one capacity}
Fix integers $C\ge A\ge1$. A menu $M$ assigns nonnegative unit profits $v_w$
to distinct integer weights $w\in[A,C]$, with unlimited copies. Write $Z$ for
the optimal profit. A feasible rule $T$ chooses a weight maximizing
$\fl{C/w}v_w$, packs $\fl{C/w}$ copies, and keeps them.
Ties and subsequent filling are arbitrary. Over menus with $Z>0$ define
\[
 \Gamma(C,A)=\sup_M Z/T,\qquad
 \Gamma_j(C,A)=\sup_{|M|\le j} Z/T,\qquad
 \Delta_j(C,A)=\Gamma(C,A)-\Gamma_j(C,A).
\]
The two optimizations may choose different weights and profits. Write
$U_j(A)=\sup_{C\ge A}\Delta_j(C,A)$ for integers $j\ge1$. For integer $H\ge A$, let $I_H$ be the
$H$ integers in $[H,2H)$, and let $\PP_H$ denote their uniform law.
Only the capacity is sampled. In the packing formulation each weight $w$
has price $1/\fl{C/w}$. A positive gap means that every optimal packing at
these prices needs more than $j$ distinct weights (Lemma~1).

\keybox{\textbf{Main result.} Fix $A$ and $0<\theta\le1$. For all sufficiently
large $j$, the positive supremum $U_j(A)$ is attained. Uniformly in $H$,
\begin{equation}\label{eq:main}
 \max_{C\in I_H}\Delta_j(C,A)\ge\theta U_j(A)
 \quad\Longrightarrow\quad
 \PP_H\{\Delta_j(C,A)>0\}\le \exp(-c j^{3/2})
\end{equation}
for some $c=c(A,\theta)>0$. In particular,
\[
 \sup_{H\ge A}\PP_H\{\Delta_j(C,A)\ge\theta U_j(A)\}
              \le\exp(-c j^{3/2}) .
\]}

\noindent
The last inequality answers the question posed in \cite[p.~13]{R1}. A window
containing no such point contributes zero. In every other window \eqref{eq:main}
controls \emph{all} positive gaps. Equality of the two suprema does not require
a menu attaining either one.

\claim{What separates the two regimes}
For fixed $A$ and any $\delta>0$, at most
$\ceil{(2+\delta)\log_2\log H}$ weights suffice for an optimum at a fraction
tending to one of $I_H$ as $H\to\infty$. Yet the minimum number required,
divided by $\log_2\log C$, has upper limit at least $2+\log 2$.
Section~\ref{sec:scope} explains why the difference in these bounds also matters
for the optimal value.

\claim{A finite illustration}
At $A=1$, $j=6$, the interval $[2048,4096)$ contains the global maximizer
$4095$. Of its $2048$ capacities, $2042$ have zero gap, four have a positive
gap below half the maximum, and two exceed half. The finite evidence is in
Appendix~\ref{sec:finite}. The proof of \eqref{eq:main} uses no enumeration.

\topic{What changes when the window can move?}\label{sec:question}
\claim{The previous boundary}
Let $d_1=1$, $d_{i+1}=d_i(d_i+1)$, $S_k=\sum_{i=1}^k1/d_i$ and
$E_j=S_\infty-S_j$. At fixed $A,j$, $\Delta_j(C,A)$ tends to $E_j$
from below in the sense of an eventual strict inequality.
Theorems 4 and 4a of \cite{R1} give, for every fixed $A$,
\[
 U_j(A)=E_j\quad (1\le j\le4),\qquad
 U_j(A)\ge\exp(-K_A 2^{j/2})\quad(j\text{ large}).
\]
The latter separates $U_j$ from every fixed positive power of $E_j$.
Neither result counts exceptional capacities in the transition range.
Indeed $H$ in \eqref{eq:main} may change with $j$.

\claim{Two estimates that overlap}
Put $K=2+\log 2$, using natural logarithms except in $\log_2$.
The two parts of the proof use the same scale $\exp(-2^{\xi j})$.
\begin{itemize}\setlength{\itemsep}{2pt}
\item \textbf{How often?} For fixed $0<\xi<1/2$, the presence of even one
gap at least $\exp(-2^{\xi j})$ confines $H$ to a range where the fraction
of positive gaps is at most $\exp(-c j^{3/2})$ (Theorem A).
\item \textbf{How high?} For fixed $a>1/K$ there exists a capacity with gap
at least $\exp(-2^{aj})$ for all sufficiently large $j$ (Theorem B).
A block of distinct primes forces extra items beyond the two groups used
in the construction of \cite[Theorem 4a]{R1}.
\end{itemize}

\claim{Deduction of the main result}
Fix $1/K<a<\xi<1/2$. For any fixed $\theta,p>0$, Theorem B gives
\[
 \frac{\exp(-2^{\xi j})}{\theta U_j(A)^p}
 \le\theta^{-1}\exp(-2^{\xi j}+p\,2^{aj})\longrightarrow0 .
\]
In particular, taking $p=1$ shows that any point reaching $\theta U_j(A)$
meets the hypothesis of Theorem A. This gives \eqref{eq:main}.
Since $E_j\le\exp(-c_0 2^j)$
for all large $j$ (Lemma 2), Theorem B also gives $U_j>E_j$.
Only finitely many capacities can exceed $E_j$ for a fixed $j$, so the maximum
is attained. This proof also explains the endpoint obstruction. The exponent
$1/2$ in the earlier construction leaves no admissible $\xi$ above it.
Any improvement strictly below $1/2$ in that exponent would open the interval.\done

\claim{What the improvement excludes}
Write $\ell_\varepsilon=\min\{j\ge1:E_j\le\varepsilon\}$ and
$s_\varepsilon=\min\{j\ge1:U_j(A)\le\varepsilon\}$. Both exist by
\cite[Theorem 4a and preceding discussion]{R1}. The recurrence gives
$\ell_\varepsilon=\log_2\log(1/\varepsilon)+O(1)$. Since $U_j\ge E_j$,
$s_\varepsilon\ge\ell_\varepsilon\to\infty$. With $j=s_\varepsilon$,
Theorem B gives $a s_\varepsilon\ge\log_2\log(1/\varepsilon)$ for small
$\varepsilon$. Letting $a\downarrow1/K$ yields
$\liminf_{\varepsilon\downarrow0}s_\varepsilon/\ell_\varepsilon\ge K$.
This rules out a leading factor of two and the scale
$U_j=\exp(-\Theta_A(2^{j/2}))$. The sharp factor remains open.

\topic{Packing with prices fixed by the original capacity}\label{sec:model}
For an integer $1\le x\le C$ put
\[
 q_x=\fl{C/x},\qquad r_x=C-q_x x,\qquad p_C(x)=1/q_x=x/(C-r_x).
\]
We keep these prices in residual problems. For periodic averages only, $r_x=C\bmod x$
is defined for every integer $C$ and positive integer $x$, without defining a price there.

\claim{Lemma 1 (menus and items)}
$\Gamma_j$ is the largest sum of prices of at most $j$ items of weights at least $A$
and total weight at most $C$. Dropping the count constraint gives $\Gamma$.
Let $m(C,A)$ be the fewest items attaining $\Gamma$. Then $\Delta_j>0$ exactly when
$m(C,A)>j$. In a minimizing optimum any $s$ items of total weight $R$ satisfy
$2^s\le R+1$.

\claim{Proof}
Normalize the largest batch profit to one. All unit profits are bounded by their prices,
and $T\ge1$. In the reverse direction list just the types in a packing and give each its
price, multiplying all except the lightest by $1-\lambda$, $0<\lambda<1$.
The lightest wins uniquely and leaves less than its own weight. Let $\lambda\downarrow0$.
This proves the assertion with a bound on types. Since $q_{bx}\le q_x/b$ for $bx\le C$,
one can merge all copies of each weight without losing profit, obtaining at most $j$ items.
The reverse inclusion is immediate. All packing maxima exist by finiteness.

Equal subset sums would yield disjoint nonempty subcollections of equal weight.
Replace the less profitable by a copy of the other, breaking a profit tie by copying
the smaller collection. A gain is impossible, and on a tie merging duplicate weights
decreases the item count. Hence the subset sums are distinct integers in $[0,R]$.\done

\claim{Lemma 2 (quotients)}
Use $d_i,S_k,E_k$ from Section~\ref{sec:question}.
A packing earning at least $S_k$ starts with $d_1,\ldots,d_{k-1}$ in increasing
order of quotients, allowing ties in the ordering. With at most $k$ items its profit
is at most $S_k$.

\claim{Proof}
Each quotient $q$ costs $1/(q+1)<x/C$, so total cost is less than one.
Since $1/(d_i+1)=1/d_i-1/d_{i+1}$, after the first $i-1$ correct quotients
the cost left is less than $1/d_i$. The next $q$ is at least $d_i$.
If it is larger, the entire suffix has profit per unit cost at most $1+1/(d_i+1)$,
so earns strictly less than $1/d_i+1/d_{i+1}$. This forces the claimed prefix,
and one remaining item can add at most $1/d_k$.\done

For $C\ge d_{k+1}$, the lightest representatives $w_i=\fl{C/(d_i+1)}+1$
have quotients $d_i$ for $i\le k$. They fit if $C>(k-1)d_{k+1}$, since the sum
is at most $C-C/d_{k+1}+k<C+1$. They eventually exceed any fixed $A$.
Thus $\Gamma_k=S_k$ eventually, $\Gamma<S_\infty$ at finite $C$,
and $\Delta_k\to E_k$ from below in the sense of an eventual strict inequality.
The recurrence gives $1/d_{k+1}<E_k<2/d_{k+1}$ and $\log d_{k+1}=\Theta(2^k)$
by $d_i^2\le d_{i+1}\le2d_i^2$ starting at $d_2=2$.

\topic{How many items can an optimum need?}\label{sec:upper}
\claim{Exchange}
Take any subcollection of an unrestricted optimum, of total weight $R$ and largest
weight $X$. If $A\le w\le R$ and $R-w$ is zero or at least $A$, then
\begin{equation}\label{eq:exchange}
                    X\ \ge\ w r_w/R .
\end{equation}
In fact, replace the subcollection by $w$ and, if positive, $R-w$.
Multiply profits by $C$ and subtract $R$. For $X<C$ this yields
\[
 \frac{RX}{C-X}\ \ge\ \sum_x\frac{x r_x}{C-r_x}
        \ \ge\ \frac{w r_w}{C-r_w}.
\]
Solving gives $X\ge w r_w C/(RC-(R-w)r_w)\ge w r_w/R$.
For $X=C$ the conclusion is immediate. A weight close to $R$ with remainder close
to its own weight therefore forces a large item.

\claim{Analytic input}
We use Suzuki's reciprocal exponential sum estimate
\cite[Lemma 3, p.~7]{Suzuki}. For $P,P',Q\ge4$, $P<P'\le2P$, and an absolute
$\gamma>0$ it gives
\begin{equation}\label{eq:suzuki}
 \left|\sum_{P<n\le P'}\exp(2\pi\mathrm i Q/n)\right|
 \ll P\exp\!\left(-\gamma\frac{(\log P)^3}{(\log Q)^2}\right)+P^2/Q .
\end{equation}
The absence of a growing prefactor in the first error will matter at the lower endpoint.

\claim{Lemma 3}
Write $L=\log C$. For small fixed $a>0$, sufficiently large fixed $B$, and all
large $C$, suppose $B L^{2/3}\le t=\log R\le2L/3$.
With $z=\exp(-at^3/L^2)$ some integer $w$ satisfies
\[
             (1-z)R<w\le(1-z/2)R,\qquad r_w>(1-z)w .
\]
\claim{Proof}
Choose $a<\min(\gamma/128,1/100)$ and $B$ so that $z<1/4$.
Here is a finite test for an interval of residues. Set $e(x)=\exp(2\pi\mathrm i x)$,
$M=\ceil{16/z^2}$ and
\[
 K_M(x)=\frac1M\left|\sum_{u=0}^{M-1}e(ux)\right|^2
       =1+2\Re\sum_{u=1}^{M-1}(1-u/M)e(ux).
\]
If the distance of $x$ to the nearest integer is at least $z/2$, the geometric
sum has modulus at most $1/|\sin(\pi x)|\le1/z$. Thus $K_M(x)\le1/16$.

Let $I$ be the interval of candidate weights in the statement. It contains
$N=zR/2+O(1)$ integers with $zR\to\infty$ uniformly.
Sum $K_M(C/w-(1-z/2))$ over $w\in I$. If there is no desired remainder
this sum is at most $N/16$. Its constant term is $N$, and for $1\le u<M$
we may use \eqref{eq:suzuki} with the displayed endpoints and $Q=uC$.
Indeed $M\le C$ for large $C$, $\log P\ge t/2$ and $\log Q\le2L$.
The absolute value of the nonconstant contribution satisfies
\[
 \left|\sum_{w\in I}(K_M(C/w-(1-z/2))-1)\right|
 \ll M\left[R\exp(-\gamma t^3/(32L^2))+R^2/C\right].
\]
After division by $N$ the first term is $O(\exp(-(\gamma/32-3a)B^3))$
and the other is $O(C^{3a-1/3})$.
Increase $B$ to make the sum exceed $N/16$, giving the claim.\done

\subpage{A deterministic estimate and the range of relevant windows}
\claim{Lemma 4}
For fixed $A$, $m(C,A)\ll_A(\log C)^{2/3}$ as $C\to\infty$.
More precisely, remove items in decreasing order of weight in a minimum-count
optimum. For $B L^{2/3}\le T\le2L/3$ the number removed to reach total remaining
weight at most $\exp T$ is at most
\begin{equation}\label{eq:det}
                  \log_2 L+O_A(1+L^2/T^2).
\end{equation}

\claim{Proof}
Lemma 2 forces the first three quotients $1,2,6$ since $S_4$ is feasible for
large $C$. The remaining total $R$ is less than $C/42$. In a step let $R'=R-X$
after removing its largest item.

For $R\ge C^{2/3}$ put $z=R/C$, $q=\fl{C/R}+1$ and $w=\fl{C/(q+1)}+1$.
Here $R-w\ge R^2/(C+R)-1\ge A$ for large $C$, $w\ge(1-2z)R$ and
\[
 0<\frac{(q+1)w-C}{w}\le\frac{(q+1)^2}{C}
 \le\frac{2C}{R^2}\le2z .
\]
Indeed $q+1\le C/R+2$ and $z<1/42$. Thus $q_w=q$, $r_w\ge(1-2z)w$.
By \eqref{eq:exchange}, $R'\le (1-(1-2z)^3)R\le6R^2/C$.
Starting below $1/7$, the quantity $6R/C$ is at most squared at every step.
After $s$ steps it is at most $7^{-2^s}$, giving at most $\log_2 L+O(1)$ steps
before $R<C^{2/3}$.

For $B L^{2/3}\le t=\log R\le2L/3$ apply Lemma 3. Since $R-w\ge zR/2\ge A$
and $X\ge(1-z)^3R$, we have $R'\le3zR$. Whenever $R'>0$ this gives
$\log R-\log R'\ge at^3/(2L^2)$ after increasing $B$.
In a band $V\le t<2V$ there are $O(1+L^2/V^2)$ steps including the exit.
Sum over $V=T,2T,\ldots$ up to $2L/3$ to prove \eqref{eq:det}.
With $T=B L^{2/3}$, Lemma 1 bounds the final count by $\log_2(R+1)=O(L^{2/3})$.\done

\claim{Localization}
For $n=\fl{\log_2 L}-b_0$ with a sufficiently large fixed integer $b_0$,
$\log d_{n+1}$ lies between $c_0 L$ and $L/2$ for some $c_0>0$.
All $n$ representatives fit and exceed $A$ for large $C$.
Consequently there are $c_1,c_2>0$ such that
\begin{equation}\label{eq:local}
 \Delta_j(C,A)<
 \begin{cases} C^{-c_1},&j\ge n,\\
 \exp(-c_2 2^j),&j<n.
 \end{cases}
\end{equation}
Use $E_n$ in the first case and $E_j$ in the second.
Every positive gap requires $m(C,A)>j$, hence $L\gg_A j^{3/2}$ for large $j$.
This also proves $U_j\le\exp(-c_A j^{3/2})$ for some $c_A>0$.
For any $0<\xi<1/2$, if $I_H$ contains a point with
$\Delta_j\ge\exp(-2^{\xi j})$, the second case is impossible and
\begin{equation}\label{eq:range}
              j^{3/2}\ll_A\log H\ll_A 2^{\xi j}.
\end{equation}

\topic{Counting exceptional capacities before choosing a remainder}\label{sec:mom}
\claim{Lemma 5 (simultaneous estimate)}
Fix $0<\eta<1/4$, $\nu>0$, and set $\alpha=1/2+\eta$, $\beta=\eta/128$.
Outside a set of $\PP_H$-probability
\begin{equation}\label{eq:exc}
        \ll \exp\!\left(-c\,j^2\right)+H^{-c}
\end{equation}
for some $c=c(\eta,\nu)>0$, every integer $2^{\nu j}\le R\le H^\beta$ admits
an integer $w$ with $R-2R^\alpha<w\le R-\fl{R^\alpha}$ and $r_w\ge w-R^\alpha$.
The estimate holds for all sufficiently large $j$, uniformly in $H\ge A$.

\claim{Many candidate weights}
For fixed $R$ let $b=\fl{R^\alpha}$. In $R-2b<w\le R-b$, at least
$c_\eta b$ integers have a prime factor $p_w>b$. To prove this, their full
$b$-term product has logarithm $b\log R+o(b)$. Primes $p\le b$ contribute at most
\[
   \log(b!)+\pi(b)\log R\le b\log b+O(b).
\]
For each $p^v\le R$ there are at most $\fl{b/p^v}+1$ multiples, and
$\pi(b)\ll b/\log b$. A larger prime occurs once and two cannot belong to the same
integer since $b^2>R$. Each contributes at most $\log R$, proving the count.

Write $\Wcal$ for these weights, $w=p_w a_w$. Let $I_w$ indicate the event
\[
              1\le w-r_w\le a_w\fl{b/a_w}.
\]
It implies the desired inequality. On a full period of $w$ the success probability
is $\rho_w=\fl{b/a_w}/p_w\ge b/(2R)$, since $a_w\le R/b=o(b)$.
Thus $S=\sum_{\Wcal} I_w$ has full-period mean $\mu=\sum\rho_w\gg R^{2\eta}$.

\claim{Where independence is valid}
On uniform residues modulo the least common multiple of any subset of $\Wcal$,
its indicators are independent. First condition on the residue modulo the least
common multiple of its cofactors $a_w$. The primes $p_w$ are distinct and exceed
every cofactor. The allowed residues form an interval of length divisible by $a_w$,
so every conditional probability remains $\rho_w$. The Chinese remainder theorem
then gives the assertion. The actual interval $[H,2H)$ may be much shorter than
this period.

\claim{Centered moments on a full period}
Write $\EE_*$ for the full-period average. For $|s|\le1$,
\[
 \EE_*\exp(s(S-\mu))\le\exp(\mu(\ee^s-1-s))\le\exp(\mu s^2).
\]
This follows by multiplying the Bernoulli factors and using $1+x\le\ee^x$.
For integers $1\le n\le\mu$ take $s=\sqrt{n/\mu}$. Since
$y^{2n}/(2n)!\le(\ee^y+\ee^{-y})/2$,
\begin{equation}\label{eq:moment}
         \EE_*(S-\mu)^{2n}\le (2n)!\,(\mu/n)^n\ee^n\le (4\ee n\mu)^n.
\end{equation}

\subpage{From full periods to the sampled interval}
\claim{Proof of Lemma 5, continued}
After expanding $(S-\mu)^{2n}$, each of its at most $R^{2n}$ ordered products
of centered indicators is bounded in absolute value by one and has period
at most $R^{2n}$. Splitting the $H$ sampled integers into full periods and one remainder bounds the
error in each average by $2R^{2n}/H$, including when there is no full period.
Take
\[
 n=\min\left\{j,\ \fl{\frac{\log H}{8\log R}}\right\}.
\]
Here $1\le n\le\mu$ for large $j$. Since $S=0$ gives $|S-\mu|=\mu$,
\[
 \PP_H(S=0)\le (4\ee n/\mu)^n+2R^{4n}/H
       \le R^{-\eta n/4}+2H^{-1/2}.
\]
Here $n\le j\le R^{3\eta/2}$ eventually and $\mu\gg R^{2\eta}$, so $\mu\ge1$.
Where $n=j$, sum the powers from $R\ge2^{\nu j}$. The resulting tail is
$O(\exp(-c\,j^2))$ by comparison with an integral.
Otherwise $n\ge\log H/(16\log R)$ and each power is at most $H^{-\eta/64}$.
There are at most $H^\beta$ terms. This proves \eqref{eq:exc}.\done

\claim{Theorem A (which windows can contain a large gap?)}
Fix $A$ and $0<\xi<1/2$. For sufficiently large $j$ and every $H\ge A$,
\begin{equation}\label{eq:rare}
 \max_{C\in I_H}\Delta_j(C,A)\ge\exp(-2^{\xi j})
 \quad\Longrightarrow\quad
 \PP_H\{\Delta_j(C,A)>0\}\le\exp(-c_{A,\xi}j^{3/2}).
\end{equation}

\claim{Proof}
A single point meeting the displayed threshold gives \eqref{eq:range}
for the \emph{whole window}. Now consider any $C\in I_H$.
Above $H^\beta$ use \eqref{eq:det} with
$T=\beta\log H\gg_\eta L$, costing at most $\log_2 L+O_{A,\eta}(1)$ items.
Outside the exceptional set, for each residual total $R$ in Lemma 5,
$w$ and $R-w$ both exceed $A$ for large $j$. By \eqref{eq:exchange},
\[
 R'\le R-(R-2R^\alpha)(R-3R^\alpha)/R\le5R^\alpha\le R^{\alpha'}
\]
for fixed $\alpha<\alpha'<1$. This phase costs at most
$\log L/\log(1/\alpha')+O(1)$ steps since each step multiplies $\log R$ by at
most $\alpha'$ while $R'>0$. A zero remainder ends the procedure immediately.
Below $2^{\nu j}$ use Lemma 1. Thus
\begin{equation}\label{eq:mcount}
 m(C,A)\le\left(1+\frac{\log 2}{\log(1/\alpha')}\right)\log_2 L
                         +\nu j+O_{A,\eta,\nu,\alpha'}(1).
\end{equation}
By \eqref{eq:range}, $\log_2 L\le\xi j+O_A(1)$. Choose $\eta,\nu$ small and
$\alpha'$ just above $1/2+\eta$ so the coefficient of $j$ is strictly below one,
possible since $2\xi<1$. This gives $m(C,A)\le j$ off the exceptional set,
hence $\Delta_j(C,A)=0$. Use $\log H\gg_A j^{3/2}$ in \eqref{eq:exc},
retaining both terms there. This proves \eqref{eq:rare}.\done

\topic{Forcing a long optimum at one capacity}\label{sec:lower}
\claim{Theorem B}
Let $K=2+\log 2$. For each fixed $A$ and every $a>1/K$, for all sufficiently
large integers $j$,
\begin{equation}\label{eq:lower}
                       U_j(A)\ge\exp(-2^{a j}).
\end{equation}
We prove the statement in three steps. We prescribe an exact residual budget, use
a dense set of primes to force many items there, and attach larger items while
controlling all their competitors. Only the ordinary prime number theorem is
needed for the primes.

\claim{Lemma 6 (prescribed budget)}
Let $N\ge2$, $B\ge1$, $c$ be integers. Set $P=N+BN+1$, $k\ge3$,
$t=d_k>10^4P^4$, $D=t(t+1)$. There is a distribution on capacities
\[
     (N+1)D-1\le C<(N+k+1)D,\qquad C\equiv c\pmod B,
\]
such that for $1\le x\le N$ and every integer $v$,
\begin{equation}\label{eq:marg}
                \Pr(C\equiv v\bmod x)\le4\gcd(x,B)/x .
\end{equation}
The lightest representatives of $d_1,\dots,d_{k-1}$ leave $W+N$ where
$W=\fl{C/(t+1)}+1>N$ has quotient $t$. Any packing into $W+N$ omitting $W$
earns at most $p_C(W)+N/C-W/C^2$.

\claim{Construction}
The $m_i=d_i+1$ for $i<k$ are pairwise coprime and their product is $t$.
Also $t/m_i\equiv-1\pmod{m_i}$ since $d_i=m_i-1$ and every later factor is
$1\bmod m_i$. Draw $z$ uniformly from $BN$ consecutive integers starting at
$\ceil{t/(8P)}$ and independently draw $b$ uniformly from $1,\ldots,BN$.
With $e_i$ the least nonnegative residue of $-z$ modulo $m_i$, put
\[
 V=(N+1)t+\sum_{i<k}e_i\,t/m_i,\qquad W=V+b-1,\qquad C=(t+1)W-b .
\]
Then $V\equiv z\pmod t$ and $C+1=(t+1)V+t(b-1)\equiv z\pmod t$.
We have $(N+1)t\le V<(N+k)t$, and
\begin{equation}\label{eq:arc}
        \frac1{8P}\le \fr{W/t}=(z+b-1)/t\le\frac1{4P}.
\end{equation}
Indeed $2BN/t<1/(8P)$. This gives the stated capacity range, $q_W=t$,
$r_W=W-b$ and the formula for $W$. The first $k-1$ representatives are
$(C+1+e_i)/m_i$, all larger than $W$. Direct subtraction gives
\[
 C-\sum_{i<k}\frac{C+1+e_i}{m_i}
 =-1+\frac{C+1}{t}-\sum_{i<k}\frac{e_i}{m_i}=W+N .
\]

\claim{Counting before conditioning}
For $u\le BN$ put $g=\gcd(t,u)$. A prescribed value of $C\bmod u$ first
requires one class of $z\bmod g$, of probability at most $2/g$.
For each compatible $z$, the progression in $b$ has step $t$, giving one class
modulo $u/g$, of probability at most $2g/u$. For $u=B$ the two probabilities
are exactly $1/g$ and $g/B$ since both periods divide $BN$.
Condition on $C\equiv c\pmod B$. An additional residue modulo $x$ is either
inconsistent or specifies one class modulo $\lcm(B,x)\le BN$. Dividing by $1/B$
proves \eqref{eq:marg}.

\subpage{Isolating the last representative and transferring a score}
\claim{Proof of Lemma 6, continued}
We show $r_x\le W-P$ if $x\le W+N$ and $x\ne W$. Otherwise put
$x=W+u$, $\delta=x-r_x$, $n=q_x-t$. Then $0<|u|\le P$, $0<\delta<2P$ and
\[
         \delta=b+(t+1)u+nx.
\]
Since $x>W-P\ge3t-P$, this implies $|n|\le2P$ and
\[
 |nW/t+u|\le(2P+P+P+2P^2)/t<1/(8P).
\]
If $n\ne0$, \eqref{eq:arc} puts the distance of $nW/t$ to the nearest integer
between $1/(8P)$ and $1/2$. If $n=0$, $u$ must be zero. Both lead to contradictions.

Multiply the profit of a packing omitting $W$ by $C$ and subtract $W+N$.
This leaves at most $(W+N)(W-P)/(C-W+P)$. For the benchmark $p_C(W)+N/C$
the analogous quantity is $W(W-b)/(C-W+b)$. Its denominator is smaller, and
\[
     W(W-b)-(W+N)(W-P)=W(P-N-b)+NP\ge W .
\]
Both denominators are positive and at most $C$, giving the claimed margin.\done

\claim{Integer score}
For a partition of $N$ define $F=\sum x r_x$ over all parts including repetitions.
At the constructed capacity $C>2N^3+N$ we have the exact identity
\begin{equation}\label{eq:score}
 C^2\left(\sum p_C(x)-N/C\right)
       = F+\sum\frac{x r_x^2}{C-r_x}
       \ \in\ [F,F+1/2)
\end{equation}
because the residual sum is at most $N^3/(C-N)$. Thus a one-unit lead
in score implies a profit advantage greater than $1/(2C^2)$.

\claim{Lemma 7 (transfer)}
Take $C$ in the support of Lemma 6 with its parameters $N,k$ and suppose $N\ge A$.
If the unique maximum-score partition of $N$ among positive
integer parts has $s\ge2$ parts, all at least $A$, then
\[
                     \Delta_{k+s-1}(C,A)>1/(2C^2).
\]
\claim{Proof}
In both problems take the $k$ representatives and one part $N$. They earn at least
$S_k+N/C$. By Lemma 2 the first $k-1$ quotients are forced in each optimum.
Replace those items by their lightest representatives without changing profit.
Lemma 6 now forces $W$, of which only one fits. A residual budget of exactly $N$
remains. The suffix is nonempty and slack can be absorbed by enlarging a part,
as prices are nondecreasing. Conversely every such partition can be appended.
The restricted suffix has at most $s-1$ items. It loses at least one unit of score
and \eqref{eq:score} gives the result.\done

\claim{What must be controlled}
The chosen parts must defeat repeated copies and arbitrary unlisted weights.
Distinct subset sums alone do not suffice. For instance $11,13,15$ have distinct
subset sums but $11+13+15=3\cdot13$.

\subpage{A prime block from ordinary density}\label{sec:prime}
\claim{Lemma 8}
For large $m$ there are $m$ distinct primes $p_i$ with sum $X=\exp(m+o(m))$,
all tending to infinity, and one residue class for $C$ modulo $\lcm(1,\ldots,X)$
in which the unique maximum-score partition of $X$ uses each $p_i$ once.

\claim{Digits with many available shifts}
Put $r=\lcm(1,\dots,m)$, $Y=4r$.
The prime number theorem gives $\log Y=m+o(m)$ and $\gg Y/\log Y$
primes in $[Y,2Y)$. Partition this interval of integers into $4m$ consecutive
bins of sizes differing by at most one. Pick one of density $\gg 1/m$.
Let
\[
 t=\ceil{(\log m)^2},\quad d=\ceil{(m+m^{2/3})/t},\quad
 Q=2^t m^4,\qquad h_i=m^2(2^t+2^i)\quad(0\le i<t).
\]
Since $\log Q^d=(\log2+o(1))m$, trimming the bin at the right to a multiple
$ZQ^d$ of $Q^d$ loses only $o(1/m)$ of its length. Write its integers as
$B_0+Zz+v$, $0\le z<Q^d$, $0\le v<Z$. At least a $c/m$ fraction of the
$d$-digit words for $z$ in base $Q$ have a prime among their $Z$ integers.

Form the tree of prefixes of these occupied words. At a node with $M$ available
digits, call an available digit $u$ good if all $u+h_i$ are available.
At most $t(Q-M)+2Q/m^2$ available digits are bad. Each missing digit can block
at most $t$ shifts, and at most $2Q/m^2$ digits overflow.
Give a good edge weight $\lambda=t/(t+1)$ and a bad edge weight one.
The sum of outgoing weights is at most
$\lambda M+(1-\lambda)(t(Q-M)+2Q/m^2)
=Q\lambda(1+2/(tm^2))$.
Summing products along paths, if $g$ is the maximum number of good digits on
a path, then
\[
 (c/m) Q^d\lambda^g
 \le Q^d\lambda^d(1+2/(tm^2))^d .
\]
Thus $d-g=O(t\log m)$ and $gt\ge m$ for large $m$.

\claim{Uniqueness with repetitions}
Take a reference prime on this path. At each of its $g$ good levels choose one
prime from each shifted child. The $gt$ primes are distinct by their first
different digit. Retain any $m$ of them. A representation of their sum $X$
using the retained primes must use exactly $m$ copies since the bin width is
less than $Y/(2m)$. Restore one copy of each omitted prime on both sides.

At the highest level with different multiplicities let $W=ZQ^{d-\ell}$ be
the place value at level $\ell$. Subtract the reference prime from each summand.
Higher levels cancel. Current-level differences from the reference are
$h_i W$ up to errors smaller than $W$, and lower-level differences are below
$W$ in absolute value. Since $2gt<m^2$, the integer codes $2^t+2^i$ must sum
to the same value on both sides at this level. Each code is at least $2^t+1$,
so the target $(t+1)2^t-1$ allows at most $t$ summands on either side.
With $n\le t$ codes the powers alone must sum to
$(t+1-n)2^t-1$, whose last $t$ binary digits are ones. This requires $n=t$
and no carries. All multiplicities agree, a contradiction.

\subpage{Forced outer weights and the size of the construction}
\claim{Proof of Lemma 8, continued}
Let $G=\prod p_i$ and $H_0=\lcm\{x\le X:\gcd(x,G)=1\}$. All selected primes
exceed $\sqrt X$, and $\fl{X/p_i}\le m$ by the bin width.
Impose $C\equiv r\bmod G$ and $C\equiv0\bmod H_0$.
The product $G H_0$ is $\lcm(1,\ldots,X)$. Every multiple $x=a p_i\le X$
has remainder $r$ since $a\le m$, $a\mid H_0$, $a\mid r$ and $r<p_i$.
All other parts have zero remainder. A partition achieving score $rX$ must
therefore consist entirely of such multiples. Expanding them gives the unique
representation just proved, ruling out even a repeated prime in one multiple.\done

\claim{Outer weights}
Choose a prime $p$ between $X$ and $2X$ and append $l\ge1$ weights.
At step $i$ let $M$ be the previous sum and take the least power $u$ of $p$ with
\[
              u\ge128\,i^2(1+\fl{\log_2 M})G M^2 .
\]
Let $U$ be the last power and $N$ the final total. Each step increases the
power, so every appended weight divides $U$. Add $C\equiv-1\bmod U$
to the preceding congruences and use Lemma 6 with $B=H_0 G U$, assuming its
size condition. At step $i$, $u$ scores $u(u-1)$. A rival omitting $u$
with every remainder at most $u-M-1$ scores at most
$(u+M)(u-M-1)<u(u-1)$. Otherwise some $x$ has
\[
             0<|x-u|\le M,\qquad 1\le x-r_x\le2M .
\]
Write $u=p^h$. If $p^a$ exactly divides $x$ then $a<h$ since $0<x<2u$
and $x\ne u$. Hence $p^a\mid x-u$ and $p^a\le M$. There are at most
$2M/p^a$ such neighbors.
For $g=\gcd(x,H_0)$, the difference $x-r_x$ is divisible by $g$.
By \eqref{eq:marg} each neighbor contributes probability at most
$(2M/g)4gGp^a/(u-M)$. Summing gives at most
\[
          (1+\fl{\log_2 M})16M^2G/(u-M)<1/(4i^2).
\]
The sum over the steps is less than $1/2$. Choose one capacity avoiding all
these events. Backwards induction forces each $u$ once and leaves the unique
prime block.

\claim{Proof of Theorem B}
We have $\log G=O(m^2)$, $\log p=O(m)$.
If $Y_i$ is one plus the log of the total after step $i$, the rounding factor
is at most $p$, so $Y_i\le2Y_{i-1}+O(m^2+\log i+\log Y_{i-1})$.
First using $\log Y_{i-1}\le Y_{i-1}$ gives $\log Y_i=O(i+\log m)$.
Substitute back and sum after dividing by $2^i$ to get
$\log N=O(2^l m^2)$, $\log B\le X\log X+O(2^l m^2)$.
For small fixed $\delta>0$ set
\[
 k=\ceil{j/(K-2\delta)},\qquad m=\fl{(\log2-\delta)k},\qquad
 l=j+1-k-m=(1-\delta)k+O(1).
\]
Then $\log P=o(2^k)$ and $\log d_k=\Theta(2^k)$, so Lemma 6 applies.
All parts exceed $A$ eventually. Lemma 7 gives $U_j>1/(2C^2)$ with
$\log C=O(2^k)$. Choose $\delta$ so that $1/(K-2\delta)<a$. Then
$\log(2C^2)=O(2^k)<2^{aj}$ for all sufficiently large $j$.\done

\topic{Support, loss and the choice of benchmark}\label{sec:scope}
\claim{Typical and extremal support}
Merging equal weights in Lemma 1 shows that $m(C,A)$ is also the minimum
number of distinct weights in an optimum. The localization argument gives
$m(C,A)\ge\log_2\log C-O_A(1)$ since the $n$ representatives attain $S_n>S_{n-1}$.
For every fixed $\delta>0$, as $H\to\infty$,
\[
 \PP_H\{m(C,A)\le\ceil{(2+\delta)\log_2\log H}\}\longrightarrow1,\qquad
 \limsup_{C\to\infty}\frac{m(C,A)}{\log_2\log C}\ge 2+\log 2 .
\]
Indeed take $j$ equal to the ceiling and $1/(2+\delta)<\xi<1/2$.
Then \eqref{eq:range} holds directly. The proof of Theorem A from that range
onward gives the first assertion. For the second, Theorem B constructs
$m(C,A)>j$ with $\log_2\log C\le k+O(1)$ and $j/k\to K-2\delta'$ for each
sufficiently small construction parameter $\delta'>0$. Let $\delta'$ decrease to zero.
Neither side identifies an exact leading coefficient.

\claim{Loss of optimal value}
In every window containing a maximizer, \eqref{eq:main} gives
$\Gamma_j=\Gamma$ on a fraction at least $1-\exp(-c j^{3/2})$ for large $j$.
Even without this premise, Section~\ref{sec:question} and Theorem A give
$\Delta_j/U_j^p\to0$ in probability uniformly in $H$ for every fixed $p>0$.

\claim{Local normalization}
Change the benchmark to the maximum over $I_H$ and hold $j$ fixed.
For $0<\theta<1$ choose $0<d<E_j$ with
$E_j-d>\theta(E_j+d)$. Once $H$ is large enough, every gap in the window lies
between $E_j-d$ and $E_j+d$. Thus every capacity reaches this local fraction
and has a positive gap. This also explains why \eqref{eq:main} needs its premise.
The peak scale matters in absolute terms as well. Since $U_j\to0$, every fixed
positive tolerance eventually exceeds every gap.

\claim{Sampling with dispersed mass}
Suppose that on each of $n$ trials the window may be chosen using the entire past.
Conditional on the past and that choice, the capacity is supported on $I_H$,
with probability at most $B/H$ per point for fixed $B\ge1$.
Counting the target points by \eqref{eq:main}
and taking a union bound gives
\[
  \Pr\{\text{some trial reaches }\theta U_j\}
          \le \min\{1,nB\exp(-c j^{3/2})\}.
\]
The argument needs no independence between choices of windows. This concerns
observing a large gap directly. Other information might independently bound it.

\claim{A distribution chosen for its residues}
Fix $1/K<a<\xi<1/2$, then choose $\delta$ for $a$ as in the proof of Theorem B.
Fix the prime block and outer powers in that construction. Use the distribution
of Lemma 6 with the prescribed congruences. Its support lies in a single
doubling interval for large $j$,
since $(N+k+1)D<2((N+1)D-1)$ as $N/k\to\infty$.
The union estimate for the outer weights gives probability greater than $1/2$
of a gap exceeding $1/(2C^2)$.
The construction gives
$\log(2C^2)<2^{aj}$ uniformly on this support for large $j$.
Thus the same \emph{absolute} threshold $\exp(-2^{\xi j})$ from Theorem A can
be reached with probability greater than $1/2$ under that law.
This calculation presumes the construction data. It gives no guarantee of
efficient search or of reaching half of $U_j$.

\claim{Scope}
The results describe the variation of two separately optimized ratios with
the integer capacity. They give no distribution of profits on a random menu,
no running-time estimate and no measure of operational risk.

\topic{Prior results and the remaining rate}\label{sec:prior}
\claim{Support in integer systems}
Oertel, Paat and Weismantel already separated typical and worst support
\cite[Theorem~2 and Appendix~A]{IPCO}. In their family, support at most $2m+2$
suffices for a density-one set of feasible right-hand sides, while some require
at least $m+d$, with $d\ge m+3$ arbitrarily large. This concerns feasibility.
For optimal solutions the same authors \cite[Theorem~1.1]{OPW} study varying
right-hand sides with a fixed matrix and objective.
Even if all possible weights in our window are listed in advance, their prices
change with $C$. If instead we freeze the one-row problem at $C$, including
a unit slack column, the largest absolute minor is $\delta=C$. At right-hand
side $C$ every basis $[w]$ gives $C/w\le C<3\delta$, outside the region
used in \cite[eq.~(3.1)]{OPW}. Their general Theorem~2.3 permits other functions but
requires establishing whole classes in translated cones. It gives a lower
asymptotic density. Here finite counts must hold uniformly as $j$ and $H$ vary.

\claim{The loss being averaged}
Aliev, Henk and Oertel \cite[Corollaries 1 and 2]{AHO} compare an integer
optimum with its linear relaxation. They maximize over right-hand sides and
average a normalized worst gap over coefficient vectors in fixed dimension.
Here both optima are integral and the counting variable is the capacity.

\claim{The knapsack benchmarks}
The rule and price normalization are classical \cite[Section~2]{KK}.
The average-performance analysis \cite[Section~3]{KKM} uses a probability model
on instances. The experiments in \cite[pp.~30--31, 38]{Iyer} generate menus and
evaluate them at ten capacities. We reoptimize both menus at each capacity.
Support bounds for one instance \cite[Theorem~3]{CS}, \cite{CGZ} and the
relaxation $\sum 1/(q+1)<1$ \cite[Appendix~A, Theorem~7]{KOW} help explain
$S_j$. The relaxation discards the requirement that the items fit on a common
integer grid. In the identity from \cite[Section~3]{R1},
\[
   \Delta_j=E_j+(S_j-\Gamma_j)-(S_\infty-\Gamma),
\]
nonnegativity of the two deficits alone does not determine which is larger.

\claim{An equivalent formulation}
On the grid $\{w/C:A\le w\le C\}$, take Harmonic with more than $C/A$
classes \cite{LL}. The charge for an item is $1/\fl{C/w}$.
The maximum charge per bin is the same as our packing objective.
For inputs with at most $j$ sizes the large-input competitive ratio is
$\Gamma_j$, as shown in \cite[Section~7]{R1}.
The large-input limit is taken first on each fixed grid. The number of
classes and the number of available sizes have separate roles.
Sharma's continuous single-bin objective \cite[Section~1.2, LP$(k,\mu)$]{Sharma}
involves no count of grid denominators. Counting differently filled bins
\cite{JOPT} is a separate notion of support.

\claim{An unresolved growth rate}
The growth rate of the smallest optimal support determines a gap exponent.
\[
 M=\limsup_{C\to\infty}\frac{m(C,A)}{\log_2\log C},\qquad
 \liminf_{j\to\infty}\frac{\log_2\log(1/U_j(A))}{j}=\frac1M
 \quad (1/\infty=0).
\]
Indeed, along a sequence realizing the first limsup take $j=m(C,A)-1$.
Here $M\ge K$ by Section~\ref{sec:scope}. The gap is positive.
Clearing denominators in the
two price sums gives $U_j\ge C^{-(2j+1)}$, since there are at most $2j+1$ terms. The extra term
$\log_2(2j+1)/j$ tends to zero, giving the upper bound. For finite $M$, at a maximizing capacity $C_*$ one has
$j<m(C_*,A)\le(M+\epsilon)\log_2\log C_*$ eventually for every $\epsilon>0$.
These capacities diverge, and Theorem B with $1/K<a<1$ excludes the second case of
\eqref{eq:local}. Thus $\log(1/U_j)\ge c_1\log C_*$, proving the reverse
inequality. For infinite $M$ it follows from $U_j\to0$.
The identity leaves the value of $M$ undetermined.

\appendix
\topic{Evidence for the finite illustration}\label{sec:finite}
\claim{Finite proposition}
Let $A=1$. In the following table, hits mean $\Delta_j\ge U_j/2$.
The strict convention gives exactly the same sets. The table lists all maximizing
window starts. Each finite maximizing capacity is unique.
\begin{center}
\renewcommand{\arraystretch}{1.22}
\begin{tabular}{@{}crrrrc@{}}
\toprule
$j$&$U_j(1)$&Peak $C$&Total hits&Best probability&Best $H$\\
\midrule
5&$15\,493/1\,210\,295\,280$&$2\,123$&$28$&$21/1\,129$&$1\,129$\\
6&$1/1\,396\,395$&$4\,095$&$2$&$1/1\,024$&$2\,048$\\
7&$1/376\,089\,168$&$47\,504$&$1$&$1/23\,753$&$23\,753$\\
\bottomrule
\end{tabular}
\end{center}
The 28 hits at $j=5$ are
\[
\begin{array}{rrrrrrrrrr}
543&676&692&870&884&990&991&1135&1155&1159\\
1254&1938&2028&2029&2033&2070&2123&2135&2162&2165\\
2169&2176&2210&2211&2213&2215&2223&2256&&
\end{array}
\]
The two at $j=6$ are $4052$ and $4095$. These are counts of capacities,
irrespective of how many optimal packings exist at a hit.

\claim{Why the window matters}
Each entry below is a count, with window length $H$ as denominator.
For $j=5$, $H=1061$ just excludes the peak. At $H=1128$ the right endpoint
excludes $2256$. The optimum at $1129$ would be missed by checking powers of two.
\begin{center}
\renewcommand{\arraystretch}{1.13}
\begin{tabular}{@{}c rrr rrr rrr@{}}
\toprule
$H$&512&1024&2048&1061&1062&1063&1128&1129&1130\\
\midrule
$j=5$&7&8&13&9&10&10&20&21&21\\
\bottomrule
\end{tabular}
\end{center}
At $j=6$ the counts at $H=2047,2048,2049$ are $1,2,2$.
At $j=7$ those at $H=23752,23753,23754$ are $0,1,1$.

\claim{What happens at 4095}
The two price optima have representatives
\[
\begin{array}{ll}
  \text{at most six items}&2048,\ 1366,\ 586,\ 82,\ 8,\ 5,\\
  \text{unrestricted}&2048,\ 1366,\ 586,\ 82,\ 8,\ 4,\ 1 .
\end{array}
\]
The last weight splits into two and the gap is
$1/1023+1/4095-1/819=1/1396395$.
In $[2048,4096)$ the exhaustive count gives six positive gaps,
including two at least half this large. Counting positive gaps alone would triple
the numerator for the half-peak question.

\claim{Absolute scale}
The peak differences in the three rows are approximately
$1.28\cdot10^{-5}$, $7.16\cdot10^{-7}$ and $2.66\cdot10^{-9}$.
Each half-peak comparison changes the absolute tolerance as $j$ changes.
The table alone does not establish monotonicity of the best half-peak probability in $j$.

\subpage{Closing the infinite ranges}
\claim{Common prefixes}
For $q=d_i$ with $q\in\{6,42\}$ and $C\ge q(q+1)(q+2)$, use the
first $i$ lightest representatives and one more item. They attain at least $S_i$,
so for every budget at least $i+1$ Lemma 2 forces the first $i-1$ quotients.
Reduce these to their minima. The remaining budget $R$ satisfies
$C/q-(i-1)\le R<C/q$. Take $w=\fl{C/(q+1)}+1$ and fill the remainder.
Indeed $R-w\ge C/(q(q+1))-i>0$. The bonus above $R/C$ is at least
\[
      1/(q(q+1))-1/C\ \ge\ 1/(q(q+2)).
\]
No quotient below $q$ fits. If all are at least $q+2$, the bonus is strictly below
$R/((q+2)C)$ by $p_C(x)<(1+1/q_x)x/C$. If the smallest is $q+1$,
that item contributes bonus below $1/((q+1)(q+2))$ and leaves total weight
below $2C/(q(q+2))$. Write $f(y)=y^2/(1-y)$. An item has bonus at most
$f(x/C)$, and $f$ is superadditive because $f(y)/y$ increases. For both $q$,
\[
       \frac1{(q+1)(q+2)}+ f\!\left(\frac2{q(q+2)}\right)
           <\frac1{q(q+2)}.
\]
Thus quotient $q$ is forced and can be reduced to $w$.
This gives three common representatives from $336$ at budgets at least four,
and four from $79\,464$ at budgets at least five, including the unrestricted case.

\claim{The cases of five and six}
For $C\ge79\,464$ the four minimal representatives leave
\[
  N=C-\fl{C/2}-\fl{C/3}-\fl{C/7}-\fl{C/43}-4,
  \qquad C/1806-4\le N<C/1806 .
\]
Merging this entire suffix into one part costs at most
$f(1/1806)=1/3259830$, below half each of the first two tabulated peaks.
Indeed the merged item earns at least $N/C$. This argument alone leaves
the seven-item comparison undecided.

\claim{A sufficient test for seven}
Choose a full optimal suffix of weight $N$ after the common prefix.
Any slack can be filled by ones. Apply \eqref{eq:exchange} to this suffix. Write
$X$ for its largest item and $R=N-X$. Put $b=1/13800$.
If $R\le bC$, keep $X$, keep the next largest $Y$ if present and merge
everything else into one part. For $R>0$, each remaining item's remainder
is at most $Y$, so the loss is bounded by
\[
 \frac{(R-Y)Y}{C(C-Y)}\le \frac{f(b)}4=\frac1{761704800}
          <\frac1{752178336}=\frac12\cdot\frac1{376089168},
\]
using the candidate peak verified below.
If $R=0$ the loss is zero.

\subpage{A finite certificate for the remaining cases}
\claim{Large capacities}
For $C\ge15\,000\,000$ set $z=1/1806$. If $R>bC$ every part is at most
$(z-b)C$. By convexity of $f$ and $0<b<z/2$, concentrate total normalized
weight at most $z$ under this cap to get bonus at most
\[
 f(z-b)+f(b)
      <\frac1{1806\cdot1807}-\frac1{15\,000\,000}.
\]
Concentration follows by shifting mass from a smaller to a larger coordinate
until a coordinate is zero or at the cap, and using monotonicity for missing mass.
But $w=\fl{C/1807}+1$ fits since $N\ge zC-4>C/1807$, using
$15\,000\,000>4\cdot1806\cdot1807$ and integrality.
It has quotient $1806$ and together with any leftover earns bonus at least
$1/(1806\cdot1807)-1/C$, a contradiction.

\claim{Middle interval}
For $79\,464\le C<15\,000\,000$, let $d=\fl{C/13800}$.
If any $1\le w\le N$ satisfies $w r_w>N(N-d-1)$, \eqref{eq:exchange}
forces $R\le d$. Test $w=N,N-1,\ldots,\max(1,N-95)$ in order.
Stop at a success or when $w^2\le N(N-d-1)$, since $w r_w<w^2$.
Solve every unscreened case exactly. Independently, $X\le N-d-1$ would bound profit
by $N/(C-N+d+2)$ since $r_x\le x-1$. For this second screen, test $N$ alone, then $(N-y,y)$ for
$1\le y\le\min(64,N-1)$. A strict improvement over the bound suffices.
Solve every inconclusive case exactly.
The first test screens $14\,625\,321$ middle capacities. The second screens
$14\,533\,290$. Neither produces an additional half hit after exact resolution.

\claim{How exact optimization is certified}
For $1\le C<79\,464$ compute five maxima (unrestricted and $4,5,6,7$)
from scratch. At remaining budget $n$ return zero for $n<A$. Otherwise initialize at $p_C(n)$ and return this value if only one item is allowed.
Classify by the largest item's quotient $q$, scanning possible largest weights
downward from $x=n$. Test only the lightest representative
$w=\max(A,\fl{C/(q+1)}+1)$, then move to $x=w-1$.
In a class the original remaining items weigh at most $u=\min(x,n-w)$ each.
Their total value is at most $(n-w)/(C+1-u)$.
If the class can improve, recurse at $n-w$ with the count reduced by one if
bounded. Dropping the sorting constraint in this recursion gives feasible packings
and includes a replacement of every original candidate. Stop if
$n(q+1)/(Cq)$ cannot improve, by the density bound for this and all later classes.

A separate recursion enumerates exact nonincreasing partitions after the proved
prefixes. It loops over all possible next weights $w$ and prunes by the bound
$n/(C+1-w)$ for items of weight at most $w$. Slack can always be absorbed
before sorting. It agrees on all $397\,315$ values.
For a finite nonempty hit set the best fraction is attained at $H=1$ or
$H=\fl{C/2}+1$ for a hit $C$, since only entry at the right can increase the
numerator. Full prefix counts independently check every start before the cutoff,
with the proven constant tails appended. The fourth budget serves as a control using
$U_4(1)=E_4$ from \cite[Theorem~4]{R1}.\done

\clearpage
\section*{\color{ink}Scope of the proof and verification}
\claim{Antecedents}
The grid reduction, subset-sum argument, quotient prefix, fixed-budget limit,
earlier lower bound and Harmonic correspondence build on \cite{R1} and the
sources cited there. An earlier unpublished working note from this project
contained the lower bound, the absolute-threshold counting argument, the rate
identity and the three finite maxima. We give the arguments here and make
explicit why a single large gap controls the frequency of all positive gaps
in the same window.

\claim{Proof and computation}
The construction uses the prime number theorem and a weighted count of digit
prefixes. Lemmas 3 and 4 use \cite[Lemma 3]{Suzuki}. The argument for
\eqref{eq:main} is independent of the enumeration in Appendix~\ref{sec:finite}.

\claim{Formal checks}
Lean 4 checks the menu interpretation, selected deterministic and counting
steps, and the relative threshold comparison conditional on two estimates.
For $A=1$ and $j=5,6$ the checks cover the unique maxima, half-peak sets
and optimal window starts. For $j=7$ they verify the gap at $47504$.
The global exclusion for seven uses the analytic cutoff and computation
in Appendix~\ref{sec:finite}. The asymptotic proof is not fully formalized.

\claim{Use of AI}
OpenAI Codex assisted with literature searches, proof development, verification
programs and typesetting, and generated most of the text.
The author has checked and understood parts of the contribution.
Python was used for the exact computations and Lean 4 for the formal checks.

\begingroup\fontsize{9.5}{10.9}\selectfont

\endgroup

\end{document}